\documentclass[10pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\DeclareMathOperator{\meas}{meas}
\title{A computable Goldbach shift for a sequence of doubled squares}
\author{Meng Tong}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Alth\"ofer, Chen, Perelli and Pintz ask for a particular shift
$\beta\in[0,1]$ for which $2\lfloor(n+\beta)^3\rfloor^2$ is a sum
of two primes for every sufficiently large integer $n$. Conditional on their
exceptional-set estimate for doubled squares, we specify such a shift by a
deterministic algorithm that approximates it with certified error. The
algorithm does not require the implied constant in the estimate.
\end{abstract}

\begin{theorem}\label{thm:main}
Assume that the number of positive integers $m\le M$ for which $2m^2$
is not a sum of two primes is $O(M^{7/12})$. There is a fixed computable
real $\beta\in[1/4,3/4]$ such that $2\lfloor(n+\beta)^3\rfloor^2$
is a sum of two primes for every sufficiently large integer $n$.
The algorithm below specifies $\beta$ without the implied constant.
\end{theorem}

The hypothesis is supplied by Theorem~1 of Alth\"ofer, Chen, Perelli
and Pintz~\cite{ACPP}, with $\phi(m)=m^2$ and $\varepsilon=1/12$.
Their proof uses Li and Liu's fourth-moment bound ($\theta<11/12$)
and major-arc estimate ($\theta<1$)~\cite[Theorem~1 and Proposition~4.1]{LL},
where $\theta$ is a common upper bound on the real parts of nontrivial
zeros of primitive Dirichlet $L$-functions. For $\theta\le7/8$,
ACPP~\cite[Sec.~2]{ACPP} cite the OpenAI preprint~\cite[Theorem~1.1]{OAI}
and its accompanying Lean scope note~\cite{OAIscope}.
We use the resulting exceptional-set estimate as input, without
reproving or independently verifying that analytic chain.
Our construction gives a computable witness for the equation~(5.5) question
in this sense, not a simple closed-form value. It makes no
claim about $\beta=0$, rational shifts, or the separate requirement that
every positive~$n$ work. Here computability means that, given $s\ge0$,
the algorithm returns a rational within $2^{-s-2}$ of the same real
number. It does not give an explicit threshold for the eventual
Goldbach property.

\section{Effective covers of the exceptional shifts}

Call $m$ bad if $2m^2$ is not a sum of two primes. Badness is decidable by
finite trial division and enumeration of prime pairs. For $j\ge0$, put
$T=2^j$ and consider the integer block $T\le n<2T$. For every such $n$
enumerate the bad $m$ in $n^3\le m<(n+1)^3$. Each yields the interval
\[
  [\,m^{1/3}-n,\;(m+1)^{1/3}-n\,).
\]
These intervals cover exactly the bad shifts for the block in $[0,1)$.
The excluded boundary value $1$ will not be needed.

For any endpoint $x$ in this construction let $g_j(x)$ be the largest
grid point at most $x$ on the grid of spacing $\delta_j=2^{-4j-8}$.
It is computable by exact comparisons of rational cubes with integers.
Replace an interval with endpoints $a,b$ by
$(g_j(a)-\delta_j,g_j(b)+2\delta_j)$, an open rational interval
containing $[a,b]$. The union of the enlarged intervals is $U_j$.
In particular, the construction never misses a bad shift that lies at
an exact floor boundary.

Each original interval has length at most $1/(3T^2)$ by the mean value
theorem. The integer ranges for the different $n$ are disjoint, and in
total contain at most $7T^3$ indices, all below $(2T)^3$. The number of
bad indices among them is $O(T^{7/4})$ by hypothesis. Each enlargement
adds less than $4\delta_j$. Hence
\begin{equation}\label{eq:mass}
  \meas(U_j)\ll T^{-1/4}+T^3\delta_j\ll 2^{-j/4}.
\end{equation}
All union lengths here and below are computed exactly by sorting
rational endpoints.

\section{Choosing one shift without the implied constant}

Set $b_j=2^{-8-\lfloor j/8\rfloor}$ and define $V_j=U_j$ if
$\meas(U_j)\le b_j$, and $V_j=\emptyset$ otherwise.
Equation~\eqref{eq:mass} implies that $V_j=U_j$ for all sufficiently
large $j$: indeed $2^{-j/4}/b_j\to0$. No estimate for the last discarded
block is needed. The budgets satisfy
\[
   \sum_{j\ge0} b_j=\frac1{16},\qquad
   \sum_{j\ge J}b_j=2^{-4-J/8}\quad(8\mid J,\ J\ge0).
\]
Let $K=[0,1]\setminus\bigcup_{j\ge0}V_j$, a closed set. The starting
interval $I_0=[1/4,3/4]$ has intersection with $K$ of measure at least
$7/16$.

Starting with $I_0$, use the following rule at stage $s=0,1,\ldots$.
Bisect $I_s$ into two closed halves. Put $J=16s+8$. For each half $H$
compute $\meas(H\setminus\bigcup_{j<J}V_j)$, and let $I_{s+1}$ be the
half with the larger value, choosing the left half in the event of a
tie. To verify the rule, write $p_s=2^{-2s-2}$. Inductively
$\meas(K\cap I_s)\ge p_s$. The selected half has stage-$J$ residual mass
at least $p_s/2$, because the two residual masses sum to at least $p_s$
(the shared endpoint has measure zero). The unprocessed tail has
measure at most $2^{-4-J/8}=p_s/8$. Thus $\meas(K\cap I_{s+1})\ge
3p_s/8\ge p_{s+1}$, establishing the induction.

The nested nonempty compact sets $K\cap I_s$ have a common point.
The interval lengths $2^{-s-1}$ tend to zero, so this point is unique;
define it to be $\beta$. The midpoint of $I_s$ is the promised rational
approximation, obtained in finitely many exact operations. Finally,
$\beta$ avoids $V_j$ for every $j$, hence $U_j$ for every sufficiently
large $j$. Those blocks cover all sufficiently large $n$, proving the
claim.

The argument is an application of the constructive Borel--Cantelli
principle (see Galatolo, Hoyrup and Rojas~\cite{GHR}). The construction
is for computability, not for efficient digit calculation.

\paragraph{Range of the method.}
An exception bound $O(M^c)$ with $0\le c<2/3$ suffices after adjusting
the budgets: the same cover has measure $O(2^{-(2-3c)j}+2^{-j})$.
Take an integer $h$ with $1/h<\min(1,2-3c)$ and an integer $B$
with $h2^{1-B}\le1/16$, and use $b_j=2^{-B-\lfloor j/h\rfloor}$.
The tail for $h\mid J$ is $h2^{1-B-J/h}$, so at each stage one can
compute $J$ with tail at most $p_s/8$. The rest of the argument is
unchanged. This variant does not change the specific algorithm above.

\paragraph{First subdivision.}
The published verification through $4\cdot10^{18}$~\cite{OHP}
covers $2m^2$ for $2\le m<256^3$. Thus the only bad index in the
first eight blocks is $m=1$, whose covering interval has length greater
than $b_0=1/256$. All eight retained unions are empty. The first
comparison is a tie, so $\beta\in[1/4,1/2]$. This is a consequence of
the published computation, not a new verification of its range.
The bracket does not settle $n=1$, which works exactly when
$\beta\ge 2^{1/3}-1$ within the bracket.

\paragraph{AI disclosure.}
The human project lead selected the research question and directed
the investigation. OpenAI models developed the construction and
drafted and checked the text. Anthropic's Claude performed a separate
line-by-line AI review and identified a correction to the interval
enlargement bound. No independent human verification or formal proof
checking is claimed.

\end{document}